\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[left=28mm,right=28mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{123852}
\definecolor{muted}{HTML}{526578}
\definecolor{accent}{HTML}{006F68}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdftitle={Invertible bilateral operator-weighted shifts with transitive commutant},
 pdfauthor={Jianuo Xu},pdfsubject={Functional analysis and operator theory},
 pdfkeywords={hyperinvariant subspace, bilateral shift, transitive commutant}]{hyperref}
\allowdisplaybreaks[1]
\newcommand{\pn}[1]{\section*{\color{ink}#1}}
\newcommand{\shd}[1]{\subsection*{\color{ink}#1}}
\newcommand{\tagh}[1]{\par\noindent\textbf{\color{accent}#1}\enspace}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathbb D}
\newcommand{\HH}{\mathcal H}
\newcommand{\B}{\mathcal B}

\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\dd}{\,d}
\newcommand{\e}{\mathrm e}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\bn}{\mathbf{1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Invertible bilateral operator-weighted shifts\\[4pt]
with transitive commutant\par}
\vspace{10pt}
{\large Jianuo Xu\par}
\end{center}
\begin{abstract}
We construct invertible bilateral shifts of infinite multiplicity with
commuting positive weights for which every nonzero vector has a dense orbit
under the commutant. In one example every weight has spectrum
$\{2^{-16},1\}$. In a second family the weights tend in norm to the identity
at both ends and can be uniformly close to it. Each shift has unit circle
spectrum. Both the shift and its adjoint are strongly stable, and the
logarithm of the inverse power norm has order $n/\log(n+2)$. For a third
construction we prove a bilateral convolution uniqueness theorem and obtain
the asymptotic constant one. In the opposite direction, a nonscalar strong
limit of the weights at one end forces a nontrivial hyperinvariant subspace
under the same commutativity and uniform positivity hypotheses. This gives
an affirmative answer to Hamid and Pearcy's Problem~4.4.
\end{abstract}
{\small\noindent\emph{2020 Mathematics Subject Classification.} 47A15, 47B37.\par
\par}

\pn{Introduction}
Let $\HH$ be a separable infinite-dimensional complex Hilbert space. Consider the shift
\[
   (Tf)_{n+1}=A_nf_n,\qquad
   f\in\ell^2(\Z,\HH),\qquad
   \sup_{n\in\Z}\bigl(\|A_n\|+\|A_n^{-1}\|\bigr)<\infty .
\]
Here $A_n\in\B(\HH)$. The subspace of vectors supported on the nonnegative integers is
invariant for $T$. It fails to be invariant for $T^{-1}\in\{T\}'$, the commutant of $T$. A closed linear subspace is
\emph{hyperinvariant} for $T$ if every member of $\{T\}'$ preserves it.
Must there be such a subspace other than $0$ and the whole space?

For scalar weights this question goes back to Shields
\cite[Question~23]{Shields}. In finite multiplicity the answer is
affirmative even without invertibility, provided the shift is nonzero
\cite[Theorem~4]{Xu}. In infinite multiplicity the answer changes
even when the weights commute and a single positive constant bounds all
of them below. We say that $\{T\}'$ is \emph{transitive} if $\{T\}'f$
is dense for every $f\ne0$. The closure of each orbit is a hyperinvariant
subspace containing $f$, so transitivity is equivalent to triviality of
the closed hyperinvariant subspaces.

\tagh{Theorem A.}There are pairwise commuting nonzero proper orthogonal
projections $E_n$ on $\HH$ such that the shift with weights
\[
             A_n=E_n+2^{-16}(I-E_n)
\]
has transitive commutant. It satisfies $\|T\|=1$ and $\|T^{-1}\|=2^{16}$.

\tagh{Theorem B.}For every $0<\varepsilon\le1$ there is an invertible shift
$T$ with transitive commutant and commuting positive weights satisfying
\[
 \e^{-2\varepsilon}I\le A_n\le I,\qquad
 \lim_{|n|\to\infty}\|A_n-I\|=0 .
\]
It has spectrum $\T=\{z\in\C:|z|=1\}$, and $T^m,(T^*)^m\to0$ strongly.
For every integer $m\ge0$,
\[
 \frac{\varepsilon m}{\log(m+2)}
 \le \log\|T^{-m}\| \le \frac{40002m}{\log(m+2)} .
\]
Thus $\|T-U_0\|\le1-\e^{-2\varepsilon}$ for the unweighted right shift $U_0$.

\shd{Related results}
The construction of OpenAI \cite{OAI} gives a quasinilpotent operator
with transitive commutant. In the bilateral shift of M\"uller and
Tomilov \cite[\S\S3--5]{MT}, the norms of the multiplication weights
decay at least exponentially at both ends. In such examples no uniform
bound on the inverses of the weights is possible. We use the idea of
intertwining two scalar fibers by changing the parameter of a function.
The issue here is to preclude an annihilating pair while keeping every
successive weight ratio bounded above and below.

Kmita and Lizama \cite[Theorem~E]{KL} already give invertible
contractions with unit circle spectrum and transitive commutant.
Each sufficiently late time of their uniformly continuous semigroup
is such an example. The semigroup and its adjoint tend strongly to
zero. See also \cite[Proposition~11.2]{KL} for the distinction between
invariant and hyperinvariant subspaces of powers. Suciu
\cite[Theorem~2.5]{Suciu} proves that a nonscalar contraction with
transitive commutant must belong to $C_{00}$, meaning that it and its
adjoint are strongly stable. Theorem~B gives such examples in shift form
with explicit positive weights approaching $I$ and quantitative control of
inverse powers.

The growth estimate can be compared with the orbit criterion of
Atzmon \cite[Theorem~1.3]{Atzmon}. For an invertible nonscalar operator,
a sufficient uniform condition resulting from that criterion is
\[
       \sum_{n\in\Z}\frac{\log^+\|T^n\|}{1+n^2}<\infty .
\]
For Theorem~B the negative powers contribute a divergent series of
order $\sum_{n\ge2}1/(n\log n)$. This comparison concerns the
operator-norm condition alone. The orbit criterion allows separate
vectors for the operator and its dual.

\shd{Method and further results}
If a commutant orbit fails to be dense, localization gives two nonzero
scalar sequences whose convolution vanishes at every integer. We translate
the parameter space to order the weights at late scales. On infinitely
many long blocks the order is strict. Each coefficient of a truncated
product then has two estimates, one from the retained pairs and one from
their complement. They are strongest in different ranges and together
force uniform smallness.

Sections~1--3 turn this smallness into a contradiction using the Mahler
measure of two polynomials. In Section~4 the slopes decrease to zero,
so the exponential loss in a degree-based bound is too large.
Propagation of a lower bound around a narrow annulus replaces that step.

In Section~5 we interpolate the negative tail on a logarithmic scale.
For this family $\log\|T^{-n}\|\sim n/\log(n+2)$. We give two proofs
of transitivity. One uses the analytic-vector conclusion of Esterle
and Volberg \cite[Theorem~5.8]{EV}. The other proves uniqueness for
a bilateral convolution with different growth profiles on the two
sides. It first reduces the allowed growth of the positive coefficients
by dividing on exponentially small disks. A second truncation then
forces the coefficients to vanish. This direct argument gives a Lean
proof of transitivity without a literature hypothesis.

Section~6 shows that a nonscalar strong subsequential limit of
$|T^n|^{1/n}$ forces a nontrivial hyperinvariant subspace. For operators
in a $\mathrm{II}_1$ factor, Haagerup and Schultz \cite[Theorem~8.1]{HS}
prove existence of the full strong limit and identify its spectral
subspaces for $[0,r]$ as hyperinvariant. Our criterion applies on any
complex Hilbert space. With commuting uniformly positive weights it
suffices that one tail have a nonscalar strong limit. This recovers the
existence assertion in Hamid and Pearcy's Problem~4.4 \cite{HP}.
The companion paper \cite[\S8]{Xu3} uses products on one fiber to give
a strictly increasing family in that problem. Here the roots converge
on the whole Hilbert sum. The scalar limit in Theorem~B does not meet
the interval hypothesis of \cite{HP}. Section~7 treats compact operators
and the failure of strong convergence in Theorem~A.

\pn{1 \quad A localization lemma}
Let $(X,\mu)$ be a probability space. For $i\in\Z$ let $x\mapsto w_x(i)$
be positive, finite and measurable. Suppose that for a constant $b_0\ge1$
\[
       b_0^{-1}\le w_x(i+1)/w_x(i)\le b_0 .
\]
On $\ell^2(\Z,L^2(X,\mu))$ take the invertible shift
\[
    (Tf)_{i+1}(x)=\lambda\,\frac{w_x(i+1)}{w_x(i)}f_i(x),
             \qquad \lambda>0 .
\]
All identities between functions hold almost everywhere. Our inner
products are conjugate linear in the first argument. Write $\ell^2(w)$
for the scalar sequence space with norm $\|(w(i)a_i)_i\|_2$.

Suppose that the commutant fails to be transitive. There are then nonzero
$f,u$ with $\la u,Cf\ra=0$ for every $C\in\{T\}'$. Choose measurable
representatives for their coordinates. Let $A$ and $B$ be the sets where
the respective sequences are nonzero. Both have positive measure.

\tagh{Localization lemma.}Suppose that $\tau$ is a measure-preserving
transformation of $X$ and that $D$ is measurable with
\[
 \sup_{i\in\Z}\frac{w_y(i)}{w_{\tau y}(i)}\le K<\infty
       \quad\text{for a.e. }y\in D,\qquad
       \mu(B\cap D\cap\tau^{-1}A)>0 .
\]
For a point $y$ in this intersection and $x=\tau y$, there exist scalar
sequences $F,b$ satisfying
\begin{equation}\label{norm}
  \|(F_i w_x(i))_i\|_2=\|(b_l/w_y(-l))_l\|_2=1,\qquad
  \sum_{i+l=p}F_i b_l=0\quad(p\in\Z).
\end{equation}
The sums converge absolutely. We may impose any additional condition
holding almost everywhere on the intersection.

\begin{proof}
For an integer $p$ and a measurable set $E$ define
\[
  (C_{p,E}v)_i(y)=\bn_{D\cap E}(y)
      \frac{w_y(i)}{w_{\tau y}(i+p)}v_{i+p}(\tau y).
\]
The quotient is bounded on $D$ by $Kb_0^{|p|}$. Preservation of measure
therefore makes this a well-defined bounded operator of norm at most
$Kb_0^{|p|}$. Substitution in either order at coordinate $i+1$ gives the
same multiplier $\lambda w_y(i+1)/w_{\tau y}(i+p)$ on $D\cap E$.
Thus $C_{p,E}$ commutes with $T$. By Cauchy--Schwarz,
the integral of the absolute sum of the terms in the pairing is at most
$Kb_0^{|p|}\|u\|\|f\|$. As $E$ is arbitrary, orthogonality implies
\[
 \sum_{i\in\Z}\overline{u_i(y)}w_y(i)
               \frac{f_{i+p}(\tau y)}{w_{\tau y}(i+p)}=0
                    \quad\text{for a.e. }y\in D .
\]
Intersect these full-measure sets over $p$, also requiring square
summability of $f(\tau y)$ and $u(y)$ and absolute convergence of all
the sums. Choose $y$ in the indicated overlap and take
$F_i=f_i(x)/w_x(i)$ and $b_l=\overline{u_{-l}(y)}w_y(-l)$.
The two sequences have finite positive weighted norms. Dividing each
by its norm gives \eqref{norm}.
\end{proof}

For any subset of the pairs $i+l=p$, Cauchy--Schwarz now gives
\begin{equation}\label{cs}
 \sum_{\text{such pairs}} |F_i|w_x(i)\,|b_l|/w_y(-l)\le 1 .
\end{equation}

\pn{2 \quad Ordered pairs of fibers}
Set $q_k=2^{k+1}$ for $k\ge0$ and let
\[
 X=\prod_{k\ge0}\Z/q_k\Z
\]
with normalized Haar measure $\mu$, the product of the uniform laws. Use representatives $0,\ldots,q_k-1$ for
comparisons. The space $\HH=L^2(X)$ is separable by cylinder approximation
and infinite dimensional by independence. It is nonatomic since prefix atoms
have masses tending uniformly to zero. Unitary identification with any
separable infinite-dimensional complex Hilbert space transports all
conclusions of Theorems~A and~B coordinate by coordinate.

List the pairs $(k,r)$ with $1\le r<q_k$ in any order without repetition, indexed by
$j=1,2,\ldots$. For the pair indexed by $j$ put
\[
 \sigma_j(x)=
 \begin{cases}
  +1 & x_k\ge r,\\
  -1 & x_k<r .
 \end{cases}
\]
Fix increasing integer endpoints $0=N_0<N_1<\cdots$. Write $j(s)$ for the
index of the block $N_{j-1}<s\le N_j$, $s\ge1$.

\shd{Obtaining overlap without a wrap in late coordinates}
Given positive-measure $A,B\subset X$, there exist an integer $m$ and a
measure-preserving translation $\tau$ of $X$ with the following properties. For
\[
 D_m=\{y:y_k\ne q_k-1\ \text{for every }k\ge m\},
\]
we have
\[
 \mu(B\cap D_m\cap\tau^{-1} A)>0,\qquad
 (\tau y)_k=y_k+1\quad(k\ge m,\ y\in D_m).
\]
To see this, let $G$ be the countable dense subgroup of finitely
supported translations. For any $a\in X$, the union
$\bigcup_{g\in G}(A-a-g)$ has full measure. Indeed its indicator is
invariant under $G$ and, by continuity of translations on $L^2(X)$,
under all of $X$. Averaging over $X$ makes it constant almost everywhere,
and the union has positive measure. Take $a=(1,1,\ldots)$. Some
$\tau y=y+a+g$ therefore gives positive overlap with $B$.
Since $\sum_{k\ge0}q_k^{-1}<\infty$, the Borel--Cantelli lemma shows
that $\bigcup_m D_m$ has full measure. Increasing $m$ past the support
of $g$ gives the two assertions.

\shd{Infinitely many strict comparisons}
For every $y\in D_m$ and $x=\tau y$, all blocks with $k\ge m$ have
$\sigma_j(x)\ge\sigma_j(y)$. For \emph{each} $k\ge m$ there is a block
with $r=y_k+1$ and therefore
\begin{equation}\label{cross}
     \sigma_j(x)=+1,\qquad \sigma_j(y)=-1 .
\end{equation}
We call such a block a crossing. Its location may depend on $y$.

Both constructions below use $w_x(0)=1$ and
\begin{equation}\label{weights}
 \log w_x(\pm n)=\sum_{s=1}^n
      \big(c_{j(s)}\sigma_{j(s)}(x)+d_{j(s)}^\pm\big),\qquad n\ge1 ,
\end{equation}
with $c_j>0$ and all three parameter sequences bounded. For $x=\tau y$ the difference
$\log w_x(\pm n)-\log w_y(\pm n)$ is nondecreasing in $n$ beyond the
last block with $k<m$. Its negative part is bounded uniformly by the
finite prefix cost $2\sum_{s:\,k(j(s))<m} c_{j(s)}$, where $k(j)$ denotes
the first entry of pair $j$. Thus the localization lemma applies with $D=D_m$.

\pn{3 \quad Proof of Theorem A}
Take $N_j=16^j$ for $j\ge1$ and $\beta=256$. Use \eqref{weights} with
$c_j=\log\beta$ and $d_j^\pm=0$, so that
\[
     h_x(i)=\sum_{s=1}^{|i|}\sigma_{j(s)}(x),\qquad w_x(i)=\beta^{h_x(i)} .
\]
The function $h_x$ is $1$-Lipschitz on $\Z$. In Section~1 take
$\lambda=\beta^{-1}$. Each weight is multiplication by
$\beta^{h_x(n+1)-h_x(n)-1}$. Both possible values $1$ and $\beta^{-2}$
occur on sets of positive measure, because each threshold separates two
nonempty sets of digits. Thus the spectral projection $E_n$ at $1$ is
nonzero and proper. These projections commute and
\[
   A_n=E_n+\beta^{-2}(I-E_n),\qquad
   A_n^{-1}=E_n+\beta^2(I-E_n).
\]
In particular $\beta^{-2}I\le A_n\le I$. The formula
$(T^{-1}f)_n=A_n^{-1}f_{n+1}$ holds for every vector. Testing vectors
supported at one coordinate and summing squared norms over all
coordinates gives $\|T\|=1$ and $\|T^{-1}\|=\beta^2$.

Assume transitivity fails. Use Sections 1 and 2 to fix $x,y,F,b$ satisfying
\eqref{norm} and infinitely many crossings \eqref{cross}. At a sufficiently late crossing
write $L=N_{j-1}$, $M=N_j$. The prefix of length $L$ costs at most $2L$
relative to either extreme slope, so
\begin{align*}
 h_x(i)&\ge |i|-2L,\qquad h_y(i)\le 2L-|i| &&(|i|\le M),\\
 h_x(i)-h_y(i)&\ge 2M-4L &&(|i|\ge M).
\end{align*}
The second inequality persists past the block because all later sign
differences are nonnegative.

\shd{A product with exponentially small coefficients}
Form $P(z)=\sum_{|i|\le M}F_i z^{i+M}$ and
$Q(z)=\sum_{|l|\le M} b_l z^{l+M}$. For $d_p=[z^{p+2M}]PQ$, each retained
pair $i+l=p$ satisfies $h_x(i)-h_y(-l)\ge |p|-4L$.
By \eqref{cs}, $|d_p|\le\beta^{4L-|p|}$. By \eqref{norm}, $-d_p$ is
the sum over the omitted pairs. For each of those, $|i|>M$ or $|-l|>M$.
Apply the gap estimate at the outside index and the Lipschitz bound to
the other function. The distance from $i$ to $-l$ is $|p|$. This gives
$h_x(i)-h_y(-l)\ge 2M-4L-|p|$. A second use of \eqref{cs} yields
\begin{equation}\label{small}
 |d_p|\le\min\{\beta^{4L-|p|},\beta^{4L-2M+|p|}\}
 \le \beta^{4L-M}\le 2^{-6M},\qquad L\le M/16 .
\end{equation}

\shd{A lower bound from one coefficient of each factor}
For a nonzero polynomial $R(z)=a\prod_{j=1}^d(z-\alpha_j)$ let
$\mathfrak m(R)=|a|\prod_j\max(1,|\alpha_j|)$. This functional is multiplicative.
By expansion each coefficient has modulus at most $2^d\mathfrak m(R)$.
Also $\mathfrak m(R)\le\max_{\T}|R|$. Indeed replace each factor with
$|\alpha_j|<1$ by $1-\overline{\alpha_j}z$. The boundary modulus is unchanged
and the new constant term has modulus $\mathfrak m(R)$, bounded by the boundary
maximum.

Fix $F_a b_d\ne0$. For all sufficiently large crossings, the two coefficients
occur in $P,Q$. Since both degrees are at most $2M$, \eqref{small} implies
\[
  0<|F_a b_d|\le 2^{4M}\mathfrak m(PQ)
  \le 2^{4M}\max_{\T}|PQ|\le (4M+1)2^{-2M}\longrightarrow0 .
\]
This contradiction proves Theorem A. \hfill$\square$

\pn{4 \quad Proof of Theorem B}
Use the same pairs and signs as in Section 2. This time take $N_0=0$ and
\[
 N_j=2^{2^j},\qquad c_j=\min\{\varepsilon,10^4/\log N_j\}
 \quad(j\ge1),\qquad 0<\varepsilon\le1 .
\]
In \eqref{weights} set $d_j^+=-c_j$, $d_j^-=c_j$. Explicitly,
\[
 \log w_x(\pm n)=\sum_{s=1}^n c_{j(s)}(\sigma_{j(s)}(x)\mp1).
\]
Take $\lambda=1$ in Section~1. The forward increments of
$\log w_x$ at the two edges joining $\pm(s-1)$ to $\pm s$, in increasing
integer order, belong to $\{0,-2c_{j(s)}\}$. Consequently $T$ is a
contraction, each $A_n$ lies between $\e^{-2\varepsilon}I$ and $I$, and both
tails converge in norm to $I$. The asserted distance from $U_0$ follows
by taking the supremum of the individual weight differences.

\shd{4.1 \quad Strong stability and inverse powers}
Almost surely $1\le x_k\le q_k-2$ for all sufficiently large $k$ since
$\sum_k 2/q_k<\infty$. Such an $x$ has infinitely many blocks of each
sign, and $c_j(N_j-N_{j-1})\to\infty$. Hence $w_x(n)\to0$ and
$w_x(-n)\to\infty$ as $n\to\infty$. On a vector supported at one integer
$i$, the multipliers for $T^n$ and $(T^*)^n$ are respectively
$w_x(i+n)/w_x(i)$ and $w_x(i)/w_x(i-n)$. Both are bounded by one and tend
to zero almost everywhere. Dominated convergence and density give strong
stability of both powers, the class $C_{00}$ property.

Put $c(s)=c_{j(s)}$ and $C_n=\sum_{s=1}^n c(s)$. At each radius $s$
the two reflected edges have total logarithmic drop $2c(s)$.
An interval of $n$ edges through the origin is contained in $[-n,n]$,
so its drop is at most $2C_n$. On either half-line the same bound follows
from monotonicity of $c(s)$. On the positive side the first $n$ edges
can all have maximal drop simultaneously. Set the finitely many digits
involved equal to zero, an event of positive measure. Testing the inverse
power on a vector supported on this cylinder at coordinate $n$ gives
\begin{equation}\label{cost}
             \log\|T^{-n}\|=2C_n  \qquad(n\ge0).
\end{equation}
For $n+1$ in block $j$ we have $N_j\le(n+3)^2$ and $n+3\le N_j^2$,
including the first block. Thus
\[
 \varepsilon/2\le c(n+1)\log(n+3)\le 20000.
\]
The increment of $C_n\log(n+2)$ is this middle term plus
$C_n\log(1+1/(n+2))$, which lies between zero and one since $C_n\le n$.
Summation and \eqref{cost} give both bounds of Theorem~B.
The inverse therefore has spectral radius one. Contractivity of $T$
places its spectrum on $\T$, and the diagonal unitaries
$f_k\mapsto \e^{\mathrm i k t} f_k$ rotate the nonempty spectrum through
arbitrary angles. Thus $\sigma(T)=\T$.

\tagh{Centering the weight on a crossing.}
Suppose transitivity fails and choose $x,y,F,b$ as before. Put $M=N_j$,
$L=N_{j-1}$ and $c=c_j$ at a sufficiently late crossing. For $z=x,y$ define
$g_z(i)=\log w_z(i)+ci$. On the crossing the outward increments of $g_x$
and $g_y$ are $c$ and $-c$ on each half-line. Every later forward increment
of either function lies in $[-c,c]$. On the central $2L$ edges its modulus
is at most $2$. Thus
\begin{align}
 g_x(i)&\ge c|i|-4L,\quad g_y(i)\le -c|i|+4L &&(|i|\le M),\label{cin}\\
 g_x(i)-g_y(i)&\ge 2cM-8L &&(|i|\ge M),\label{cout}\\
 |g_z(i)-g_z(t)|&\le c|i-t|+6L &&(i,t\in\Z).\label{clip}
\end{align}
Here \eqref{cout} uses the monotonicity of the difference after the crossing.

\shd{4.2 \quad Propagation on a thin annulus}
For each crossing use the Laurent polynomials
\[
  P(z)=\sum_{|i|\le M} F_i\e^{-ci}z^i,\qquad
  Q(z)=\sum_{|l|\le M} b_l\e^{-cl}z^l .
\]
The factor $\e^{-c(i+l)}$ is constant on $i+l=p$. In the convolution the
conversion from the weighted absolute values in \eqref{cs} to the new ones
is exactly $\exp(-g_x(i)+g_y(-l))$. Thus the calculation in Section 3,
now using \eqref{cin}--\eqref{clip}, gives
\[
 \abs{[z^p]PQ}\le
 \min\{\exp(8L-c|p|),\exp(14L-2cM+c|p|)\}
 \le\exp(16L-cM).
\]
In detail, when one index is outside the cut, use \eqref{cout} there and
\eqref{clip} over distance $|i-(-l)|=|p|$. For the retained indices use
$|i|+|l|\ge|p|$. The absolute convergence in \eqref{norm} justifies the split.

On $\mathcal A=\{z:\e^{-c/2}<|z|<\e^{c/2}\}$, \eqref{cin} implies
\[
   \log |P|,\ \log |Q|\le U_*:=4L+\log(2M+1).
\]
Indeed the centered coefficients are bounded by $\exp(4L-c|i|)$ and
$\exp(4L-c|l|)$ respectively. Each polynomial has a point on $\T$ with
modulus at least a fixed $\delta\in(0,1]$, possibly at different points.
To see this, use one fixed nonzero Laurent coefficient in each and integrate
on $\T$ to extract it. The two centering factors at fixed indices tend to one.

\tagh{A rotation estimate.}Let $r=|q-d|$ and suppose $f$ is holomorphic
on a neighborhood of the closed disk $\overline D(q,r)$, with
$|f|\le\e^U$ there and $|f(q)|\ge\e^{U-K}$ for $K\ge0$. Then some $q'$
in that disk satisfies
\begin{equation}\label{rot}
        |q'-d|\le r/2,\qquad |f(q')|\ge\e^{U-7K}.
\end{equation}
When $r>0$, apply the maximum modulus principle to
$\prod_{j=-3}^3 f(q+\e^{\mathrm i j}z)$ on $|z|\le r$. At a point on
the boundary where the product is at least as large in modulus as at
zero, every factor is at least $\e^{U-7K}$ in modulus. Among the seven
rotations one is within half a radian of the direction of $d-q$, since
the successive angular gaps are at most one. The corresponding point
gives \eqref{rot}. For $r=0$ take $q'=q$.

\tagh{A disk estimate.}Suppose that $f$ is holomorphic near
$\overline D(d,R)$, $R>0$, that $|f|\le\e^U$ there and that
$|f(q)|\ge\e^{U-K}$ for $|q-d|\le R/2$. Write $\mathcal M$ for
normalized angular average on its boundary. Then
\begin{equation}\label{mean}
                 \mathcal M\log|f|\ge U-4K .
\end{equation}
Indeed, apply the Poisson--Jensen inequality at $q$ to $\log|f|$.
The Poisson kernel relative to normalized angular measure is at least
$1/4$, and $U-\log|f|$ is nonnegative. Its average is therefore at
most $4K$. Isolated boundary zeros have integrable logarithms and do
not affect the estimate. In particular, if $|f(q)|\ge\e^{-B}$ and
$g$ is holomorphic near the same disk with $|fg|\le\e^L$, then
\begin{equation}\label{division}
                 |g(d)|\le \exp(L+3U+4B).
\end{equation}
This follows by subtracting \eqref{mean} with $K=U+B$ from the upper
bound for $\mathcal M\log|fg|$ and using the submean inequality at $d$.
The conclusion is immediate if $g(d)=0$.

\tagh{Moving the lower bounds to a common circle.}For each of $P,Q$
follow the shorter arc from its good point to $1$ in
$h=\lceil112/c\rceil$ equal steps. Each step has length at most
$\pi/h<c/32$. Starting with $K=U_*+|\log\delta|$, maintain a point
within $c/32$ of the current stop. Its distance to the next stop is
at most $c/16$, so the disk used in \eqref{rot} lies within distance
$c/8$ of $\T$, hence in $\mathcal A$. Applying \eqref{rot} with the
next stop as $d$ restores the distance bound and multiplies the loss
by seven. Since $7^h\le\e^{230/c}$, each polynomial has a point
within $c/32$ of $1$ with log modulus at least
$U_*-\e^{230/c}(U_*+|\log\delta|)$.

Apply \eqref{mean} twice on the circle of center $1$ and radius $c/16$.
There $|\log|z||\le c/8$. All exponents in the product have modulus
at most $2M$. The two lower bounds and the coefficient estimate yield
\[
 2U_*-8\e^{230/c}(U_*+|\log\delta|)
 \le \mathcal M\log|PQ|
 \le \log(4M+1)+16L-\tfrac34cM.
\]
Along sufficiently late crossings, $L=\sqrt M$, $c=10^4/\log M$ and
$\e^{230/c}=M^{0.023}$. Dividing by $M/\log M$, the left bound tends to
zero and the right bound tends to $-7500$. This contradiction proves
Theorem~B. \hfill$\square$

\pn{5 \quad An example from interpolated weights}

In this example the commuting positive weights converge in norm to $I$.
The shift $T$ has spectrum $\T$, both $T^n$ and $(T^*)^n$ converge
strongly to zero, and the inverse powers satisfy
\[
   \log\|T^{-n}\|\sim d(n),\qquad d(n)=\frac{n}{\log(n+2)} .
\]
After the common reduction in Sections~5.1--5.2, Sections~5.3--5.4
give one proof via an analytic vector. Sections~5.5--5.7 prove a
bilateral uniqueness theorem that yields transitivity directly.

\shd{5.1 \quad Construction and power bounds}
Give $Y=(\mathbb R/\Z)^{\mathbb N_0}$ normalized Haar measure $\nu$.
Write $x_j$ for twice the representative in $[0,1)$ of coordinate $j$ of $x$,
minus one. These digits have the product of the uniform laws on $[-1,1)$.
The fiber $L^2(Y,\nu)$ is separable by second countability and infinite
dimensional, for instance by the orthogonal coordinate functions.

Interpolate the values $g_x(2^j)=10^{-3}2^{j/2}x_j$ affinely between successive
nodes and extend constantly on $[0,1]$. Put $a_x(0)=0$ and
\[
 a_x(n)=n^{0.97}\exp(g_x(\log n))\quad(n\ge1),\qquad
 w_x(-n)=\e^{a_x(n)},\quad w_x(n)=\e^{-d(n)}\quad(n\ge0).
\]
These functions of $x$ are measurable. The absolute slope of $g_x$ on
$[2^j,2^{j+1}]$ is at most $10^{-3}(1+\sqrt2)2^{-j/2}$. The pieces agree
at the nodes, so $0.02$ is a global Lipschitz constant. Hence
\begin{equation}\label{power}
 \left(\frac mn\right)^{0.95}
 \le \frac{a_x(m)}{a_x(n)}
 \le \left(\frac mn\right)^{0.99}
 \qquad (1\le n\le m).
\end{equation}
In particular $\e^{-0.001}n^{0.95}\le a_x(n)\le \e^{0.001}n^{0.99}$ for
$n\ge1$.

A profile is a nondecreasing subadditive sequence $u$ on the nonnegative
integers with $u(0)=0$, $u(1)\le2$, $u(n)\to\infty$ and
\[
   u(n+1)-u(n)\le u(n)/n\longrightarrow 0\qquad(n\ge1).
\]
Both $a_x$ and $d$ are profiles. Indeed $d$ is increasing since
$\log(s+2)>s/(s+2)$ for $s\ge1$, and the ratios $u(n)/n$ decrease
for both sequences. Applying this ratio inequality separately to the two
summands proves subadditivity. Comparing $n+1$ with $n$ gives the increment
bound. For $a_x$ the bound tends to zero uniformly in $x$.

On $\ell^2(\Z,L^2(Y,\nu))$ take the right shift with multiplication weights
$A_i=M_{w_x(i+1)/w_x(i)}$. They commute and satisfy
$\e^{-2}I\le A_i\le I$ and $\|A_i-I\|\to0$ at both ends. The inverse
is the left shift with reciprocal weights on the same edges.
For $n\ge0$ and every $i$, subadditivity on each side of zero gives
\[
 \frac{w_x(i)}{w_x(i+n)}\le \exp(a_x(n)+d(n)).
\]
This is the multiplier of $T^{-n}$ from $i+n$ to $i$, and for $i=0$
it equals $\e^{d(n)}$. Thus
\[
 d(n)\le\log\|T^{-n}\|\le d(n)+2n^{0.99}.
\]
Since $n^{0.99}=o(d(n))$, the asserted asymptotic follows. Contractivity,
subexponential inverse growth and rotation covariance give $\sigma(T)=\T$.
On a vector supported at $i$, the multipliers for $T^n$ and $(T^*)^n$
are $w_x(i+n)/w_x(i)$ and $w_x(i)/w_x(i-n)$, respectively. Both tend to
zero and are bounded by one. Dominated convergence and density of finite
sequences prove strong convergence of both powers to zero.

\shd{5.2 \quad Raising the late digits}
Suppose that the commutant fails to be transitive and take the sets $A,B$
from Section~1. Let $\delta_j=(j+2)^{-2}$ and regard $\delta$ as an element
of $Y$. Let $G$ be the countable dense subgroup of finitely supported
rational translations. The union
\[
 \bigcup_{s\in \delta+G}\{y\in Y\mid s+y\in A\}
\]
has positive measure and is $G$-invariant, hence conull by the translation
argument of Section~2. The probability that adding $\delta_j$ wraps the
$j$th representative around zero is $\delta_j$. By Borel--Cantelli only
finitely many such events occur almost surely. Countability now yields
one $s\in\delta+G$ and one $m$ such that $\tau y=s+y$ satisfies
\[
 \nu(B\cap D\cap\tau^{-1}A)>0,\qquad
 D=\{y\mid (\tau y)_j=y_j+2\delta_j\ \text{for all } j\ge m\}.
\]
Here the equality is in real digits. The translation preserves Haar measure.

For $y\in D$ and $x=\tau y$, the node differences
\[
   g_x(2^j)-g_y(2^j)=2\cdot10^{-3}2^{j/2}\delta_j
   \qquad(j\ge m)
\]
are positive and tend to infinity. Affine interpolation gives
$a_x(n)\ge a_y(n)$ when $\log n\ge 2^m$, and $a_x(n)/a_y(n)\to\infty$.
For smaller $n$ use $a_y(n)\le2n$. Thus
$w_y(i)\le\exp(2\exp(2^m))w_x(i)$ uniformly on $D$. Section~1 supplies
a pair $x,y$ and nonzero $F,b$ satisfying \eqref{norm}. With $a=a_y$,
the first norm in \eqref{norm} gives
\begin{equation}\label{interp-decay}
  |F_n|\le \e^{d(n)},\qquad
  |F_{-n}|\le\exp(C_p-p\,a(n))\quad(n\ge0,\ p>0).
\end{equation}
Indeed $a_x(n)\ge p\,a(n)$ eventually for each fixed $p$, and the
constant $C_p$ absorbs the remaining terms.

\shd{5.3 \quad An alternative reduction via analytic vectors}
Set $v(i)=1/w_y(-i)$, so $v(n)=\e^{-a(n)}$ and $v(-n)=\e^{d(n)}$
for $n\ge0$. Multiplication by $v$ maps $\ell^2(v)$ unitarily onto
ordinary $\ell^2(\Z)$, taking the right translation to the shift $S_v$
with weights $v(i+1)/v(i)$. Use the latter coordinates throughout. Define
\[
 M=\left\{\xi\in\ell^2(\Z)\ \middle|\
     \sum_{i\in\Z} F_{k-i}\frac{\xi_i}{v(i)}=0
     \ \text{for every }k\in\Z\right\}.
\]
For each fixed $k$ the comparison in Section~5.2 and bounded adjacent
ratios imply $1/v(i)=w_y(-i)\le C(k)w_x(k-i)$. By \eqref{norm},
$(F_{k-i}/v(i))_i\in\ell^2$. All sums converge absolutely and define
continuous constraints, so $M$ is closed. It contains the nonzero vector
$(b_i v(i))_i$ by both the second norm and the convolution in \eqref{norm}.
It excludes the point mass at zero since $F\ne0$. Reindexing gives
invariance under both $S_v$ and $S_v^{-1}$.

We use the translation-invariant case of
\cite[Theorem~5.8, p.~214]{EV}. For the weights satisfying the conditions
below, that theorem generates a closed translation-invariant subspace by
translates of its part supported on the nonnegative integers. We need only
that this part is nonzero when the subspace is nonzero and proper.
Multiplication by $v$ preserves support, so this consequence holds in our
coordinates.

First $v$ belongs to the class $\mathcal S$ of that paper. Interchanging
the two profiles in Section~5.1 gives a bounded invertible contraction
$S_v$ with
$d(n)\le\log\|S_v^{-n}\|\le d(n)+a(n)$, using $i=-n$ for the lower
bound. It has circle spectrum by the same argument. The remaining
conditions hold with both exponents equal to $2$.

\tagh{(i)}The series $\sum_{n\ge1}\log v(-n)/n^2$ diverges. Its terms
$1/(n\log(n+2))$ dominate the successive increments of $\log\log(n+2)$.

\tagh{(ii)}The sequence $(\log v(-n))(\log n)^2/n=(\log n)^2/\log(n+2)$
is nondecreasing for $n\ge1$. Both $\log n$ and
$\log n/\log(n+2)$ increase, since $\log(n+2)-\log n$ decreases.

\tagh{(iii)}For $\alpha=2>3/2$, the sequence $v(-n)/n^\alpha$ is
eventually log-concave. Indeed, writing $\ell=\log(s+2)$,
\[
  \frac{\dd^2}{\dd s^2}\bigl(s/\ell-2\log s\bigr)
  =\frac{2s-(s+4)\ell}{(s+2)^2\ell^3}+\frac{2}{s^2}\le0
\]
once $s\ge2$, $\ell\ge4$ and $\ell^3\le s/8$.

\tagh{(iv)}Subadditivity gives an exact maximum at $k=0$ in the
positive-side quotient. Thus the ratio used just before the cited theorem is
\[
  \frac{\log\bigl(\sup_{k\ge0}v(k)/v(n+k)\bigr)}{\log v(-n)}
   =\frac{a(n)}{d(n)}\longrightarrow 0 ,
\]
below the required upper limit $1/200$.

Apply this consequence to $M$ and choose a nonzero $\xi\in M$ supported
on the nonnegative integers. Put $h_j=\xi_j/v(j)$ for $j\ge0$. Then
for some $C\ge0$,
\begin{equation}\label{interp-h}
 h\ne0,\qquad |h_j|\le\exp(C+a(j)),\qquad
 \sum_{j\ge0}h_jF_{k-j}=0\quad(k\in\Z).
\end{equation}
This is the only use of the external input in this argument.

\shd{5.4 \quad Analytic truncation with zeros allowed}
We show directly that \eqref{interp-decay} and \eqref{interp-h} imply
$F=0$. The proof works for any $a$ with $a(0)=0$, $a(1)\ge1/2$ and
the relative bounds \eqref{power}. These imply subadditivity as above,
$a(n)\ge\sqrt n/2$ and $a(n)=o(n)$. An extra constant factor in the
positive-index bound of \eqref{interp-decay} is harmless.

\tagh{A discrete scale.}For $t>0$ set
$\Lambda(t)=\sup_{j\ge0}(a(j)-tj/32)$, finite by sublinearity.
We use
\begin{equation}\label{scale}
 \frac1{4t}\le\Lambda(t),\qquad
 2^{17}\Lambda(2t)\le\Lambda(t),\qquad
 \Lambda\bigl(a(N)/N\bigr)\le32^{100}a(N)
\end{equation}
for $0<t\le1$ and $N\ge1$. For the first bound take
$j=\lceil1/t\rceil^2$ and use $\lceil1/t\rceil\le2/t$.
For the second, $a(2^{18}j)\ge 2^{17}a(j)$ by \eqref{power}, and
the linear penalties scale exactly. For the last, put $J=32^{100}N$.
Then $a(J)\le32^{99}a(N)$, which bounds all $a(j)$ for $j\le J$.
For $j>J$ the decreasing ratio gives $a(j)/j\le a(N)/(32N)$.

Consequently if $|c_j|\le\exp(D+a(j))$ for any real $D$, then
\begin{equation}\label{interp-series}
 \left|\sum_{j\ge0}c_j z^j\right|\le\exp(D+200\Lambda(t))
 \qquad (|z|\le1-t/8,\ 0<t\le1).
\end{equation}
Indeed $1-t/8\le \e^{-t/32}(1-t/16)$, so the sum of absolute values
is at most $\exp(D+\Lambda(t))16/t$. Use $16/t\le64\Lambda(t)\le
\exp(199\Lambda(t))$.

\tagh{Finding a lower bound.}Write $h(z)=\sum_{j\ge0}h_jz^j$, a nonzero
analytic function in the open unit disk $\D$. For $|\zeta|=1$ put $z_t=(1-t)\zeta$.
We claim that a constant $K\ge0$ independent of $t$ and $\zeta$ gives
\begin{equation}\label{interp-good}
 \exists q,\qquad |q-z_t|\le t/8,\qquad
 |h(q)|\ge\e^{-K\Lambda(t)}
 \qquad (0<t\le1/2).
\end{equation}
For $1/4\le t\le1/2$ a fixed lower bound $\e^{-B_0}$ suffices.
Indeed every point of $\{|z|\le3/4\}$ lies in some open disk of radius
$1/32$ about a point where $h$ is nonzero, by the identity theorem.
Take a finite subcover and then $B_0\ge0$ large enough for its centers.

Suppose $0<t\le1/4$ and $|h|\ge\e^{-B}$ at some point within $t/4$
of $z_{2t}$, where $B\ge0$. Put $U=C+200\Lambda(t)$.
Apply the rotation estimate of Section~4.2 four times, first targeting
$z_{3t/2}$ and then targeting $z_t$ three times. The successive distances
to the targets are at most
\[
      3t/8,\qquad 7t/16,\qquad 7t/32,\qquad 7t/64 .
\]
Indeed, starting within $r$ of $z_x$ and targeting $z_y$ with $y\le x$,
we use a disk of radius at most $x-y+r$ and obtain an error at most
$(x-y+r)/2$. The disk lies in $|z|\le1-y+2r\le1-t/8$ in all four
applications. By \eqref{interp-series} the upper bound is $\e^U$
throughout. Starting with deficit $U+B$ from this upper bound, we end
with $|h|\ge\exp(U-7^4(U+B))$ within $t/8$ of $z_t$.
By \eqref{scale}, the choice $K=4B_0+20000C+10^6$ gives
\[
  2401\bigl(C+200\Lambda(t)+K\Lambda(2t)\bigr)\le K\Lambda(t).
\]
Starting at a dyadic multiple of $t$ in $[1/4,1/2]$ and halving proves
\eqref{interp-good}.

\tagh{Truncation.}For $N\ge1$ set $H_N(z)=\sum_{j\ge0}F_{j-N}z^j$,
analytic in $\D$ since $d(j)=o(j)$. At $k=j-N$, split the convolution
in \eqref{interp-h} after index $j$. For every $p>0$ this gives
\[
 \begin{aligned}
 {}[z^j](hH_N)&=-\sum_{m\ge1}h_{j+m}F_{-N-m},\\
 \big|[z^j](hH_N)\big|&\le\exp(D_p-p\,a(N)+a(j)).
 \end{aligned}
\]
Indeed use the exponent $p+2$ in \eqref{interp-decay} and the inequalities
$a(j+m)\le a(j)+a(m)$ and $(p+2)a(N+m)\ge p\,a(N)+2a(m)$.
The remaining series $\sum_{m\ge1}\e^{-a(m)}$ converges. Hence $D_p$
is independent of $j,N$.

For $0<t\le1/4$ the closed disk about $z_t$ of radius $t/4$ lies in
$|z|\le1-t/8$. On it \eqref{interp-series} bounds $|hH_N|$ by
$\exp(D_p-p\,a(N)+200\Lambda(t))$ and $|h|$ by $\e^U$.
The point in \eqref{interp-good} lies within half the disk radius.
The disk estimate \eqref{division} therefore gives
\[
 |H_N(z_t)|\le
 \exp\bigl(D_p+3C-p\,a(N)+(800+4K)\Lambda(t)\bigr).
\]
In particular no condition on the zeros of $h$ is needed.

Take $t=a(N)/N$ and $K_1=(800+4K)32^{100}$. For fixed $k\in\Z$
and all large $N$, we have $0<t\le1/4$, $0\le N+k\le2N$ and
$-(N+k)\log(1-t)\le3a(N)$ since $-\log(1-t)\le3t/2$.
By \eqref{scale} and Cauchy's estimate at degree $N+k$,
\[
 |F_k|\le\exp\bigl(D_p+3C+(K_1+3-p)a(N)\bigr).
\]
Fix $p=K_1+4$ and let $N\to\infty$. Every $F_k$ vanishes, contradicting
\eqref{norm}. This proves transitivity for the interpolated shift using
the input of Section~5.3. \hfill$\square$

\shd{5.5 \quad A bilateral uniqueness theorem}

We now give a direct proof of transitivity. The two factors of the
convolution may both have infinitely many nonzero terms in each direction.
We truncate the negative tail of the second factor at two different
lengths. The longer truncation improves the growth bound for the first
factor. That improvement makes the shorter truncation effective.

\tagh{Bilateral uniqueness theorem.}
Let $c,a$ each satisfy \eqref{power}, with value zero at $0$ and
value at least $1/2$ at $1$. Suppose $c(n)/a(n)\to\infty$. For either
sequence $u$ write $w_u(-n)=\e^{u(n)}$ and $w_u(n)=\e^{-d(n)}$ for $n\ge0$.
If
\begin{equation}\label{bilat}
 \sum_{i\in\Z}|F_iw_c(i)|^2+\sum_{i\in\Z}|b_i/w_a(-i)|^2<\infty,
 \qquad \sum_{i\in\Z}F_i b_{k-i}=0 \quad(k\in\Z),
\end{equation}
then $F=0$ or $b=0$.

\begin{proof}
Assume $b\ne0$. The two square sums give \eqref{interp-decay} for $F$
up to a constant in the positive bound, since $c(n)\ge p\,a(n)$
eventually for every $p>0$. They also give $|b_n|\le C\e^{a(n)}$
and $|b_{-n}|\le C\e^{-d(n)}$ for $n\ge0$. In particular
\[
  B_m(z)=\sum_{i\ge-m}b_i z^i,\qquad
  H_N(z)=\sum_{i\ge-N}F_i z^{i+N}
\]
are holomorphic for $0<|z|<1$, and $H_N$ extends to zero.
We use $\Lambda$ from Section~5.4 for the profile $a$.
Throughout this proof, constants in $O(\cdot)$ may depend on the two
profiles and sequences. All estimates as $t\downarrow0$ are uniform in
the angle. In addition to \eqref{scale}, we have
$\Lambda(t)\le t^{-105}$ for sufficiently small $t$. Indeed, for
$j\ge (32a(1)/t)^{100}$ the upper bound $a(j)\le a(1)j^{0.99}$
gives $a(j)\le tj/32$. For smaller $j$, $a(j)=O(t^{-99})$.

\tagh{Two truncation lengths.}
For $0<t<1/16$ let $s=-\log(1-t)$ and put
\[
 L=L(t)=\lfloor\e^{1/(64t)}\rfloor,\qquad
 D_s(m)=d(m)-sm,\qquad K=K(t)\in\arg\max_{m\ge0}D_s(m).
\]
We take the maximum over integers. It exists by sublinearity.
The numerator of $d''(x)$ in Section~5.3 is nonpositive for $x\ge0$
by $\log(x+2)\ge2(x+1)/(x+3)$. Thus $D_s$ is nondecreasing up to $K$
and nonincreasing thereafter. For small $t$,
\begin{equation}\label{limitsLK}
 d(m)\ge32tm\ (0\le m\le L),\qquad
 d(m)\le64tm\ (m\ge L),\qquad L\le K\le\e^{1/t}.
\end{equation}
The first two inequalities follow from $\log(m+2)$, and the first
holds up to $4L$ for small $t$. As $t\le s\le2t$,
$D_s(4L)\ge120tL>d(L)$, proving the lower bound on $K$.
The upper bound follows from $D_s(K)\ge0$.

Write
\[
 \mathcal B_t=\{1-4t\le |z|\le1-t/8\},\qquad
 \mathcal N_t=\{z\ne0\mid |\log|z|+s|\le\eta\},
 \qquad \eta=\e^{-4/t}.
\]
For small $t$, $\mathcal N_t\subset\mathcal B_t$, and
$-8t\le\log|z|\le-t/8$ on $\mathcal B_t$. Put $M(t)=\e^{1/(256t)}$.
Then, for some $A>0$,
\begin{align}
 |B_L(z)|&\le\exp(A\Lambda(t)) &&(z\in\mathcal B_t),\label{Bupper}\\
 |B_L(z)-B_{L(2t)}(z)|&\le\exp(-M(t)) &&(z\in\mathcal B_t),\label{Bchange}\\
 |B_K(z)-B_L(z)|&\le\exp(-M(t)) &&(z\in\mathcal N_t).\label{Bpeak}
\end{align}
For \eqref{Bupper} use \eqref{interp-series} for $B_0$. Each negative
term of $B_L$ is bounded by $C\e^{-24tm}$ at index $-m$.
There are at most $\e^{1/t}$ such terms, and in \eqref{Bchange} each
has $m>L(2t)$. In \eqref{Bpeak}, $L<m\le K$ implies
$d(m)+m\log|z|\ge D_s(L)-\eta K\ge30tL-1$. The two error bounds
follow since $tL(2t)$ dominates $M(t)+1/t$.

\shd{5.6 \quad A lower bound in every direction}

Write $z_t=(1-t)\zeta$ for $|\zeta|=1$. For a fixed $G>0$ we seek
\begin{equation}\label{Bgood}
  \exists q,\qquad |q-z_t|\le t/8,\qquad
  |B_{L(t)}(q)|\ge\exp(-G\Lambda(t))
\end{equation}
for all sufficiently small $t$ and every $\zeta$. The initialization
in Section~5.4 used a single analytic function. Here the negative
truncation changes with $t$, so we first spread a weaker estimate
from one angle to the whole circle.

\tagh{Propagation in angle.}
For a fixed $t$, call a direction good with loss $V$ if
\eqref{Bgood} holds with $V$ in place of $G\Lambda(t)$. Put
$E(t)=\e^{1/(1024t)}$. At every sufficiently small $t$ there is a
direction good with loss $E(t)$. Indeed, choose $j$ with $b_j\ne0$.
On $|z|=1-t$ a Laurent coefficient gives
$\max|B_{L(t)}|\ge |b_j|(1-t)^j$ once $L(t)\ge-j$.

Suppose a direction at $2t$ is good with loss $V\le E(2t)$.
Its witness lies in $\mathcal B_t$. By \eqref{Bchange} we may replace
$B_{L(2t)}$ there by $B_{L(t)}$ at cost one in the loss.
The four rotations of Section~5.4 take place in $\mathcal B_t$.
For the inner boundary, a disk centered within $r$ of $z_x$ and
aimed at $z_y$ has $|z|\ge1-2x+y-2r$. Substituting the successive
radii and errors gives $|z|\ge1-4t$ in each case. With
$U=A\Lambda(t)$, the resulting loss at $t$ is at most
$7^4(U+V+1)$.

We may now turn by any angle of absolute value at most $10^{-6}$.
Take $h=\lceil1/(20000t)\rceil$ equal steps. Each chord has length
at most $t/8$. From a point within $t/8$ of one stop the next is
within $t/4$. A single rotation \eqref{rot} restores the $t/8$
error bound, and the entire disk stays in $\mathcal B_t$.
Since $7^h\le\exp(3+1/(10000t))$, the new loss is at most
\[
  \exp(3+1/(10000t))\bigl(U+7^4(U+E(2t)+1)\bigr)\le E(t).
\]
Here $U$ grows at most polynomially and
$1/10000+1/2048<1/1024$. Thus halving the depth enlarges the good
arc by $10^{-6}$ in each direction. A fixed finite number $J$ of
halvings covers the whole circle. For any sufficiently small final
$t$, start at $2^Jt$. This proves the claim with loss $E(t)$ for all
angles simultaneously.

\tagh{Improving the loss.}
Choose $t_0>0$ small enough for the preceding estimates. On
$[t_0/2,t_0]$, choose $G$ so that $G\Lambda(t)\ge E(t)$.
Increase $G$ so that by \eqref{scale}
\[
  7^4\bigl(A\Lambda(t)+G\Lambda(2t)+1\bigr)\le G\Lambda(t)
  \qquad(0<t\le t_0/2).
\]
At $2t$ take the better of the losses $E(2t)$ and $G\Lambda(2t)$.
The first permits the change of truncation, and the second controls
the result of the four radial rotations. Dyadic induction gives
\eqref{Bgood}.

\tagh{Shrinking the disk.}
Set $\rho=\e^{-8/t}$. The closed disk of radius $\rho$ centered at
$z_t$ lies in $\mathcal N_t$ by the mean value theorem for $\log$.
We claim that somewhere within $\rho/2$ of $z_t$,
\begin{equation}\label{Bsmall}
   |B_K|\ge\exp(-C_1 t^{-110}).
\end{equation}
Start with $q$ from \eqref{Bgood}. If $|q-z_t|>\rho/2$, apply the
maximum modulus principle to $B_L(z)/(z-z_t)^m$ on the annulus
$\rho/2\le |z-z_t|\le t/4$, with
$m=\lceil2((A+G)\Lambda(t)+1)\rceil$.
The outer boundary gives a value strictly below the modulus at $q$
by \eqref{Bupper} and $2^m>\exp((A+G)\Lambda(t))$. On the inner
boundary some point therefore satisfies
\[
   |B_L|\ge\exp(-G\Lambda(t))(4\rho/t)^m.
\]
In either case the logarithmic loss is $O((1+\Lambda(t))/t)$.
Now \eqref{Bpeak} and $\Lambda(t)\le t^{-105}$ give \eqref{Bsmall}.

\shd{5.7 \quad The two product estimates}

For a positive weight $W$ on $\Z$, suppose
\begin{equation}\label{budget}
  \sup_{k\in\Z}\sum_i |F_i| W(i)\frac{|b_{k-i}|}{w_a(i-k)}\le C_W.
\end{equation}
At degree $j\ge-m$ of $B_mH_N$ put $k=j-N$. The coefficient is
the part of the convolution at $k$ retained on $-N\le i\le k+m$.
It equals the negative of the complementary part by \eqref{bilat}.
Thus the modulus of this Laurent term at $z$ is at most $C_W\e^V$
if on either part we have
\begin{equation}\label{term}
  \log w_a(i-k)-\log W(i)+j\log|z|\le V.
\end{equation}
If $V=V_0-\delta|j|$ with $0<\delta\le1$, summing over all $j$
costs at most $4/\delta$ by the geometric series.

\tagh{First estimate.}
Take $W=w_c$, $m=K$, $N=0$, $z\in\mathcal N_t$.
Cauchy--Schwarz gives \eqref{budget}. Fix $D\ge0$ with $a(n)\le D+c(n)$.
We prove \eqref{term} with $V=D+\Lambda(t)+4-\eta|j|$.

For $j\ge0$ use the complementary part. If $i<0$, subadditivity bounds
the difference of the logarithms by $D+a(j)$. Use
$a(j)\le\Lambda(t)+tj/32$ and $\log|z|\le-t/8$.
If $i>j+K$, put $l=i-j>K$. The difference is $d(l+j)-d(l)$,
at most $sj$ by monotonicity of $D_s$ beyond $K$.
For $j\le\e^{2/t}$ we have $2\eta j\le2$. For larger $j$ use instead
$d(l+j)-d(l)\le d(j)\le tj/2$ and $\log|z|\le-t+\eta$.
For $j<0$ use the retained part. Here $0\le i\le i-j\le K$,
so $D_s(i)\le D_s(i-j)$. The left side of \eqref{term} is then
at most $\eta|j|$, and $2\eta|j|\le2\eta K\le2$.

Since $-\log\eta=4/t\le16\Lambda(t)$, we obtain
\[
    |B_K(z)H_0(z)|\le\exp(O(\Lambda(t)))\qquad(z\in\mathcal N_t).
\]
Also $|B_K|\le\exp(O(\Lambda(t)))$ there by
\eqref{Bupper} and \eqref{Bpeak}. Apply \eqref{division} on the
disk of radius $\rho$ about $z_t$, using \eqref{Bsmall}. We get
$|H_0(z_t)|\le\exp(C_2 t^{-110})$. Cauchy's estimate with
$t=1/(32768\log(n+2))$ now gives
\begin{equation}\label{gain}
   |F_n|\le\exp(C_3+d(n)/4096)\qquad(n\ge0).
\end{equation}
Indeed the radial cost is at most $2tn$, and
$(\log(n+2))^{110}=o(d(n))$.

\tagh{Second estimate.}
Fix $p>0$, let $t=a(N)/N$ and take $m=L(t)$, $z\in\mathcal B_t$.
Change the weight to
\[
  W(-n)=\e^{(p+1)a(n)},\qquad W(n)=\e^{-d(n)/2048}\qquad(n\ge0).
\]
Now $(F_iW(i))$ is absolutely summable by \eqref{gain} and
\eqref{interp-decay} with exponent $p+2$. The sequence
$(b_i/w_a(-i))$ is bounded, giving \eqref{budget}.
For some $D_p\ge0$ we have
\[
 p\,a(l)\le D_p+d(l)/4\quad(l\ge0),\qquad
 p\,a(N)\le d(L)/4\quad(N\text{ sufficiently large}).
\]
Indeed $a(l)=O(l^{0.99})=o(d(l))$, and $L\ge N$ eventually since
$t\log(N+2)\to0$.

We use $V=D_p-p\,a(N)+\Lambda(t)-t|j|/32$ in \eqref{term}.
For $j\ge0$ and $i<-N$, the difference of the logarithms is at most
$a(j)-p\,a(N)$ by subadditivity. In the other omitted range
$i>j-N+L$, set $l=i-j+N>L$ and write $i_+=\max(i,0)$. Since
$i_+\le l+j$ and $\log(l+2)\ge1/(64t)$, we have
\[
 \log w_a(l)-\log W(i)
 \le -d(l)+d(i_+)/2048
 \le -d(l)+d(l)/2048+tj/32 .
\]
Use $d(l)\ge4p\,a(N)$ and $\log|z|\le-t/8$ in these two ranges.

For $j<0$ use the retained part. Put $l=i-j+N$ and $i_-=\max(-i,0)$.
Then $|j|\le l\le L$, $i_+\le l$ and $N\le i_-+l$.
Consequently $p\,a(N)\le p\,a(i_-)+D_p+d(l)/4$ and
\[
 \log w_a(l)-\log W(i)
 \le -d(l)-(p+1)a(i_-)+d(l)/2048
 \le D_p-p\,a(N)-d(l)/2 .
\]
By \eqref{limitsLK}, $d(l)/2\ge16t|j|$, while
$j\log|z|\le8t|j|$. This proves the desired estimate.

Summing as before and using $\log(32/t)\le128\Lambda(t)$ gives
\[
 |B_L(z)H_N(z)|\le
 \exp\bigl(C_p-p\,a(N)+1000\Lambda(t)\bigr)\qquad(z\in\mathcal B_t).
\]
Use \eqref{division} on the disk of radius $t/4$ about $z_t$ with
\eqref{Bupper} and \eqref{Bgood}. By \eqref{scale},
\[
 |H_N(z_t)|\le\exp\bigl(C'_p+(C_4-p)a(N)\bigr)
\]
with $C_4$ independent of $p$. As at the end of Section~5.4, taking
$p=C_4+4$ and extracting degree $N+k$ gives $F_k=0$ for every $k$.
\end{proof}

\tagh{Application.}
For the pair in Section~5.2, take $c=a_x$, $a=a_y$. The separation
$c(n)/a(n)\to\infty$ and \eqref{norm} give \eqref{bilat} with two
nonzero factors, which the theorem excludes. This proves transitivity
of the interpolated shift directly.

\pn{6 \quad Nonscalar strong limits}

\shd{6.1 \quad A criterion for powers of a bounded operator}
\tagh{Proposition.}Let $V$ be a bounded operator on a complex Hilbert space
and let $n_j$ be integers tending to infinity. Discard a finite prefix so that $n_j>0$. If
\[
  X_j=|V^{n_j}|^{1/n_j}\longrightarrow X
  \quad\text{strongly}
\]
and $X$ is nonscalar, then $V$ has a nonzero proper closed hyperinvariant
subspace.

\tagh{Proof.}The operators $X_j$ are positive and
$\|X_j\|=\|V^{n_j}\|^{1/n_j}\le\|V\|$, so $0\le X\le\|V\|I$.
For each $D\in\{V\}'$ and $n=n_j$ we have
\[
 \|X_j^n Dv\|=\|V^n Dv\|=\|D V^n v\|
 \le \|D\|\,\|X_j^n v\|.
\]
Here we used $\||A|v\|=\|Av\|$, valid also when $A$ has a kernel.

Since $X$ is self-adjoint and nonscalar, its spectrum contains two points
$s<t$. Choose $s<a<b<t$ and define the continuous functions
\[
 \varphi(r)=\min\{1,\max\{0,a-r\}\},\qquad
 \psi(r)=\min\{1,\max\{0,r-b\}\}.
\]
Both $\varphi(X)$ and $\psi(X)$ are nonzero by the continuous functional
calculus. For every positive operator $Y$ and integer $n\ge1$,
\[
 \|Y^n\varphi(Y)v\|\le a^n\|v\|,\qquad
 b^n\|\psi(Y)v\|\le\|Y^n v\|.
\]
Indeed $r^n\varphi(r)\le a^n$ for $r\ge0$. For the second inequality the
continuous function $q(r)=\psi(r)(b/\max\{b,r\})^n$ takes values in
$[0,1]$ and satisfies $q(r)r^n=b^n\psi(r)$. Thus
\[
 \|\psi(X_j)D\varphi(X_j)\|\le \|D\|(a/b)^{n_j}\longrightarrow0.
\]
Uniform polynomial approximation on $[0,\|V\|]$ gives strong convergence
of each continuous function of $X_j$ to the same function of $X$.
Products of uniformly bounded strongly convergent sequences converge
strongly to the product of the limits. Hence
$\psi(X)D\varphi(X)=0$ for every $D\in\{V\}'$.

Choose nonzero $f=\varphi(X)v$ and $u=\psi(X)w$. Then
$\la Df,u\ra=0$ for every $D\in\{V\}'$. The closure of $\{V\}'f$
contains $f$, lies in $u^\perp$ and is invariant under $\{V\}'$.
\hfill$\square$

\shd{6.2 \quad Limits on the whole shift space}
Allow either direction $d\in\{-1,1\}$ and write
\[
 (T\xi)_{i+d}=W_i\xi_i,\qquad cI\le W_i\le CI,\qquad 0<c\le C.
\]
Assume the weights commute pairwise and $W_{kd}\to L$ strongly as
$k\to+\infty$. Then $cI\le L\le CI$ and on $\ell^2(\Z,\HH)$ we have
\[
 |T^m|^{1/m}\longrightarrow I\otimes L
 \quad\text{strongly},\qquad ((I\otimes L)\xi)_i=L\xi_i.
\]

To prove this, let $J_i$ embed the fiber at coordinate $i$ and put
\[
 G_{i,m}=\exp\left(\frac1m\sum_{r=0}^{m-1}\log W_{i+rd}\right)
 \qquad(m\ge1).
\]
The logarithms commute, so $G_{i,m}$ is positive and
$G_{i,m}^m=W_{i+(m-1)d}\cdots W_i$. It follows that
$T^mJ_i=J_{i+md}G_{i,m}^m$. Distinct input coordinates have orthogonal
images, whence
\[
 (T^m)^*T^m J_i=J_iG_{i,m}^{2m},\qquad
 |T^m|^{1/m}J_i=J_iG_{i,m}.
\]
The second identity follows from the first by applying the function
$r\mapsto r^{1/(2m)}$ to both positive operators. The intertwining
identity passes from polynomials to continuous functions by uniform
approximation on a compact interval containing both spectra.

For fixed $i$, $W_{i+rd}\to L$ strongly as $r\to\infty$.
Continuity of the logarithm on $[c,C]$ gives strong convergence of the
logarithms to $\log L$. Their Ces\`aro means have the same strong limit
and spectra in $[\log c,\log C]$. Applying the exponential gives
$G_{i,m}\to L$ strongly. This proves the asserted convergence on finitely
supported vectors, and the bound $\||T^m|^{1/m}\|\le\|T\|$ extends it
by density to the entire Hilbert space.

A nonscalar $L$ makes $I\otimes L$ nonscalar, so the proposition applies.
For the right shift of the introduction this covers a nonscalar limit of
$A_i$ at $+\infty$. A nonscalar limit at $-\infty$ works as well, since
$(T^*\xi)_{i-1}=A_{i-1}\xi_i$. Apply the result for $d=-1$ to $T^*$
and take the orthogonal complement of the resulting subspace. Indeed
$D\in\{T\}'$ implies $D^*\in\{T^*\}'$.

\shd{6.3 \quad The question of Hamid and Pearcy}
The preceding criterion answers the question of Hamid and Pearcy
\cite[Definitions~2.1--2.2 and Problem~4.4]{HP} affirmatively.
On an infinite-dimensional separable complex Hilbert space $\HH$, let
$(P_i)_{i\in\Z}$ be pairwise commuting positive operators with
$\sigma(P_i)\subseteq[\theta,1]$ for a fixed $0<\theta<1$. The hypotheses
on the two strong limits $L_\pm=\lim_{k\to\infty}P_{\pm k}$ are
\[
 \sigma(L_\pm)=[\theta,1],\qquad
 \sigma_{\mathrm p}(L_\pm)\subseteq(\theta,1),
\]
where $\sigma_{\mathrm p}$ denotes the point spectrum.
In their matrix the diagonal acts first, followed by the unweighted left
shift. With weights indexed by the input coordinate this gives
\[
 (T\xi)_{i-1}=W_i\xi_i,\qquad
 W_i=\begin{cases}
   P_i & i<0,\\
   I & i=0,1,\\
   P_{i-1} & i\ge2.
 \end{cases}
\]
Thus $\theta I\le W_i\le I$ and $W_{-k}=P_{-k}$ for $k\ge1$.
Section~6.2 gives the strong limit $I\otimes L_-$ for the roots of
the moduli of the powers of $T$. The distinct spectral values $\theta$
and $1$ make $L_-$ nonscalar. This argument uses only the negative
limit and requires no restriction on its eigenvalues.

Finally, if $U$ is a unitary from $\HH$ onto $\ell^2(\Z,\HH)$ with
$US=TU$, then $U\{S\}'U^*=\{T\}'$. The inverse image under $U$ of the
subspace obtained for $T$ is a nontrivial closed hyperinvariant subspace
for $S$.

Another deduction for these commuting weights is given in
\cite[\S8]{Xu3} using Ji and Yang \cite[Proposition~3.4]{JY}.
It selects a fixed vector of slow growth along a subsequence to compare
with the quadratic forms of the roots at a second vector. In Section~6.1
the low spectral cutoff varies with the power, so no such selection is
needed. The limits in Theorem~B and Section~5 are scalar. Theorem~A
exhibits a different obstruction, as we now show.

\pn{7 \quad Midpoint projections and compact operators}

We return to the shift of Theorem~A. The same sequence of projections
shows that neither tail of the weights converges on any nonzero vector
and that the fiber algebra in \cite[Remark~17]{Xu} contains no nonzero
compact operator. We then pass from the fiber to the full commutant.

\shd{7.1 \quad Half-period translations}
Let $j_k$ index the threshold $(k,q_k/2)$ and put
\[
 L_k=N_{j_k-1},\qquad M_k=N_{j_k},\qquad
 H_k=\{x\in X\mid x_k\ge 2^k\},\qquad P_k=M_{\bn_{H_k}}.
\]
The indices $j_k$ are distinct, so $j_k\to\infty$ even for an arbitrary
enumeration of the thresholds. On the first positive edge of this block,
the height increases precisely on $H_k$. Thus $E_{L_k}=P_k$.

Let $t_k\in X$ have $k$th coordinate $2^k$ and all other coordinates
zero. Translation by $t_k$ interchanges $H_k$ and its complement.
The unitaries $U_kv(x)=v(x+t_k)$ satisfy
$U_kP_k=(I-P_k)U_k$ and converge strongly to $I$, since $t_k\to0$
in the product topology and translations act continuously on $L^2(X)$.
For fixed $u,v\in\HH$, contractivity of $I-P_k$ gives
\[
 \la u,P_kv\ra
 =\la U_ku,(I-P_k)U_kv\ra
 =\la u,v\ra-\la u,P_kv\ra+o(1).
\]
Hence $P_k\to I/2$ in the weak operator topology.

If $A_nv$ converged in norm as $n\to+\infty$, then
$P_kv=(A_{L_k}v-\beta^{-2}v)/(1-\beta^{-2})$ would converge in norm
to its weak limit $v/2$. But
$\|P_kv\|^2=\la v,P_kv\ra\to\|v\|^2/2$, which forces $v=0$.
Since $h_x$ is even, reflection reverses the sign of each height
increment. The two weight values therefore interchange, giving
$A_{-n-1}=(1+\beta^{-2})I-A_n$. The same conclusion holds as
$n\to-\infty$.

\shd{7.2 \quad Compact operators in the fiber algebra}
Define $W_0=I$ and $W_{n+1}=A_nW_n$ for $n\in\Z$. Then $W_n$ is
multiplication by $\beta^{h_x(n)-n}$. For each fixed $n$, both this
function and its reciprocal are bounded by $\beta^{2|n|}$. Consider
\[
 K_B=\sup_{n\in\Z}\|W_nBW_n^{-1}\|,\qquad
 \mathfrak B_0=\{B\in\B(\HH)\mid K_B<\infty\}.
\]
Fix $B\in\mathfrak B_0$ and abbreviate $L=L_k$, $M=M_k$.
The last $M-L$ signs contributing to $h_x(M)$ are all $+1$ on $H_k$
and all $-1$ off $H_k$. Thus $h_x(M)\ge M-2L$ on $H_k$ and
$h_x(M)\le 2L-M$ on its complement. In particular,
\[
 \|P_kW_M^{-1}\|\le\beta^{2L},\qquad
 \|W_M(I-P_k)\|\le\beta^{2L-2M}.
\]
Inserting the conjugate at $M$ yields
\begin{align*}
 \|P_kB(I-P_k)\|
 &=\|(P_kW_M^{-1})(W_MBW_M^{-1})(W_M(I-P_k))\|\\
 &\le K_B\beta^{4L-2M}\longrightarrow0,
\end{align*}
since $16L\le M$ and $M\to\infty$.

Suppose $B$ is compact. For fixed $v\in\HH$, take a subsequence along
which $B(I-P_k)v$ converges in norm to some $w$. Its weak limit gives
$w=Bv/2$. Along this subsequence,
\[
 \|P_kw\|\le\|w-B(I-P_k)v\|+\|P_kB(I-P_k)\|\,\|v\|\longrightarrow0.
\]
Yet $P_kw$ converges weakly to $w/2$. Thus $w=0$ and $Bv=0$.
This proves that every compact member of $\mathfrak B_0$ vanishes.

\shd{7.3 \quad Compact operators in the commutant}
Write $\mathcal C=\{T\}'$. Let $J_j$ insert a vector at coordinate $j$
and $\pi_i$ read coordinate $i$. For $D\in\mathcal C$ put
$D_{i,j}=\pi_iDJ_j$. The identity $DT=TD$ gives
$D_{i+1,j+1}A_j=A_iD_{i,j}$. On the diagonal, invertibility propagates
this relation in both directions, so
\[
 W_nD_{0,0}W_n^{-1}=D_{n,n},\qquad \|D_{n,n}\|\le\|D\|.
\]
Consequently $D_{0,0}\in\mathfrak B_0$. If $D$ is compact, then
$D_{0,0}$ is compact as well, hence zero by Section~7.2.

Fix $e=J_0v$ with $v\ne0$. For each compact $D\in\mathcal C$ and
every $C\in\mathcal C$, the operator $CD$ is again a compact member
of $\mathcal C$. Thus $\pi_0CDe=(CD)_{0,0}v=0$. The orbit
$\mathcal C De$ lies in the proper closed subspace $\ker\pi_0$.
By Theorem~A this forces $De=0$ for every compact
$D\in\mathcal C$. Applying this conclusion to $DC$ gives $DCe=0$
for all $C\in\mathcal C$. The density of $\mathcal C e$ now gives
$D=0$. Since every bounded finite-rank operator is compact, both
exclusions also hold for finite rank. \hfill$\square$

\pn{Formalization and scope}
Lean checks Theorem~A and Section~7 on one witness, Theorem~B on a
separate family, and the results of Section~6. The formalization also
proves the bilateral uniqueness theorem and the full interpolation
example, including transitivity, by the direct argument in
Sections~5.5--5.7. None of the nine comparison targets assumes a
result from the literature. For the alternative proof in
Sections~5.3--5.4 the weight tests and analytic truncation are verified.
The analytic-vector consequence of \cite[Theorem~5.8]{EV} remains an
explicit premise of that alternative argument only.
In Sections~2--4 the Lean indices for block $j$ and step $s$ are $j-1$
and $s-1$.

\smallskip
\noindent\emph{Proof files.}
The \href{https://github.com/x-jn/invertible-operator-shifts}{source repository}
contains the Lean~4.37.1 project, its dependency manifest and a
table matching results to declarations. The comparison statements are
in \texttt{lean/Challenge.lean}. The complete proofs are imported by
\texttt{lean/Solution.lean}. The two results for the direct argument
are \texttt{IBWSRegistry.bilateral\_uniqueness} and
\texttt{IBWSRegistry.interpolation}.

\smallskip
\noindent\emph{Disclosure.} OpenAI models including Codex were used
extensively for the proofs, manuscript and Lean code. No independent human
verification is claimed. Lean checks the formal statements.

\smallskip
\noindent\emph{License.} Original text and proof code
\textcopyright\ 2026 Jianuo Xu,
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party material retains its own terms.

\clearpage
\begingroup
\renewcommand{\refname}{\color{ink}References}

\endgroup
\end{document}